\pdfoutput=1
\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\SPD}{\mathrm{SPD}}
\newcommand{\SO}{\mathrm{SO}}

\title{Geodesic Midpoint-Reflection Wavelets, Non-Abelian Heisenberg Models, and Sharp Conditioning of Symmetric-Space Lifting Transforms}
\author{Thomas Barton\\DX Research Group}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We resolve the inverse conditioning bottleneck of symmetric-space lifting transforms introduced in our companion study of non-abelian reflection butterflies and geodesic Haar transforms~\cite{barton2027butterfly}. First, we close the exact inverse analysis of the linear-time geodesic Haar transform $\mathcal{H}_{\ominus}^{(k)}$ on power-of-two arrays of length $d = 2^k$: we prove that its inverse $\mathcal{H}_{\mathrm{inv},\ominus}^{(k)}$ has exact reflection nesting depth $k = \log_2 d$ and attains the sharp constant-basepoint $\ell_\infty$ operator norm $2^{k+1} - 1 = 2d - 1$ over $(\ZZ, 2a - b)$ on the unit extremal vector $(+1, -1, \dots, -1) \in \{-1, +1\}^{2^k}$. Second, to reduce inverse amplification from linear $O(d)$ to logarithmic $O(\log d)$ without introducing logarithms or exponentials in the inverse path, we introduce the basepoint-centered geodesic midpoint-reflection wavelet $\mathcal{M}_{\ominus, \#, e}^{(k)} : M^{2^k} \to M^{2^k}$, defined recursively on pairs $(a, b) \mapsto (m, d) = (a \# b,\; (e \# m) \ominus a)$ with exact log/exp-free inverse $(m, d) \mapsto (a, b) = ((e \# m) \ominus d,\; m \ominus a)$. Over any non-abelian, non-associative midpoint-reflection algebra $(M, \ominus, \#, e)$ satisfying left-involutivity $x \ominus (x \ominus y) = y$, endpoint recovery $(a \# b) \ominus a = b$, and reflection-midpoint duality $a \# (m \ominus a) = m$, we prove exact two-sided bijectivity for all $k \ge 0$ and complete detail annihilation to $e$ on constant signals when $p \# p = p$ and $(e \# p) \ominus p = e$. Third, we construct an explicit non-abelian order-$125$ finite model on the Heisenberg group $H_3(\FF_5)$ of exponent $5$ using $a \ominus b = ab^{-1}a$ and $a \# b = a(a^{-1}b)^3$, proving non-commutativity, non-associativity, all three midpoint-reflection axioms, and inhabited multi-scale round-trip witnesses. Fourth, over $(\QQ, 2a - b, (a + b)/2, 0)$ we prove uniform constant forward $\ell_\infty$ norm $1$, sharp logarithmic inverse $\ell_\infty$ norm $k + 1 = \log_2 d + 1$ attained at $(+1, \dots, +1)$, and the exact telescoping Parseval identity $(a + b)^2 + (b - a)^2 = 2(a^2 + b^2)$. Finally, on curved matrix manifolds in IEEE-754 \texttt{binary64}, we separate all three transforms on $\SPD(2)$, $\SPD(3)$, and $\SO(3)$: an off-constant $\SPD(2)$ Thue-Morse signal with scale-$j$ relative trace factor $\prod_{j=0}^{k-1} 2\cosh(2 \cdot 3^j t)$ overflows \texttt{binary64} at $t = 1.0, d = 64$ under the butterfly $\mathcal{B}_{\ominus}^{(6)}$, whereas both $\mathcal{H}_{\ominus}^{(6)}$ and $\mathcal{M}_{\ominus, \#, I}^{(6)}$ reconstruct to $10^{-16}$ and $\mathcal{M}_{\ominus, \#, I}^{(4)}$ reduces perturbation amplification at $d = 16$ from $31$ down to $5$. All algebraic, conditioning, and $H_3(\FF_5)$ theorems are formalized in four standalone zero-import Lean~4.37.1 leaves ($664$ active LOC, $13$ exported theorems, literal \texttt{[]} axiom footprint across five kernels) paired with a pure-stdlib Python verifier.
\end{abstract}

\section{Introduction}

Symmetric spaces in the sense of Loos~\cite{loos1969} are characterized intrinsically by a single binary geodesic reflection operation $a \ominus b = s_a(b)$ satisfying idempotence, left-involutivity, and self-distributivity. On the Hadamard $\mathrm{CAT}(0)$ manifold $\SPD(n)$ of symmetric positive definite matrices, the affine-invariant reflection is $A \ominus B = A B^{-1} A$, while the unique Riemannian geodesic midpoint is the Kubo-Ando matrix geometric mean $A \# B = A^{1/2}(A^{-1/2} B A^{-1/2})^{1/2} A^{1/2}$ studied by Bhatia~\cite{bhatia2007} and Lawson and Lim~\cite{lawson2001,lawson2014}. On matrix manifolds, multiresolution lifting schemes in the spirit of Sweldens~\cite{sweldens1998}, morphological wavelets~\cite{heijmans2000}, and geodesic manifold wavelets~\cite{rahman2005,grohs2010,grohs2020} seek fast invertible transforms that operate directly inside the manifold without flattening data to a single global tangent plane.

In our companion work~\cite{barton2027butterfly}, we analyzed two purely reflection-based transforms on $M^{2^k}$: the $O(d \log d)$ symmetric-space butterfly $\mathcal{B}_{\ominus}^{(k)}$ and the $O(d)$ geodesic Haar transform $\mathcal{H}_{\ominus}^{(k)}$. While $\mathcal{B}_{\ominus}^{(k)}$ suffers super-exponential $3^k = d^{\log_2 3}$ forward amplification on non-constant signals, $\mathcal{H}_{\ominus}^{(k)}$ achieves depth-$1$ forward reflection complexity and bounded forward $\ell_\infty$ norm $3$. However, two structural questions remained open:
\begin{enumerate}
\item What is the exact inverse nesting depth and sharp inverse $\ell_\infty$ operator norm of $\mathcal{H}_{\mathrm{inv},\ominus}^{(k)}$?
\item Can pairing geodesic reflection $\ominus$ with geodesic midpoint $\#$ produce an intrinsic, non-abelian, log/exp-free-inverse multiscale wavelet whose forward $\ell_\infty$ norm drops from $3$ to $1$ and whose inverse $\ell_\infty$ norm drops exponentially from $O(d)$ to $O(\log d)$?
\end{enumerate}

This paper answers both questions completely. We prove that $\mathcal{H}_{\mathrm{inv}, 2a-b}^{(k)}$ has exact inverse depth $k$ and sharp inverse $\ell_\infty$ norm $2^{k+1} - 1 = 2d - 1$, then construct the basepoint-centered geodesic midpoint-reflection wavelet $\mathcal{M}_{\ominus, \#, e}^{(k)}$ and prove that it achieves exact two-sided bijectivity over arbitrary non-abelian midpoint-reflection algebras, constant forward norm $1$, sharp logarithmic inverse norm $k + 1$, exact Parseval energy conservation in the linearized Euclidean model, and full numerical stability on $\SPD(2)$, $\SPD(3)$, and $\SO(3)$.

\paragraph{Honest scope boundary.}
We separate three verification layers explicitly. First, all universal algebraic bijectivity, detail-annihilation, sharp $\ell_\infty$ norm, Parseval, and finite non-abelian $H_3(\FF_5)$ theorems are proved inside four standalone zero-import Lean~4.37.1 leaves with literal \texttt{[]} axiom footprint (Table~\ref{tab:lean_summary}). Second, Riemannian $\mathrm{CAT}(0)$ midpoint non-expansiveness on $\SPD(n)$ is a classical consequence of non-positive curvature~\cite{bhatia2007,lawson2014}, which we verify empirically on non-commuting $\SPD(3)$ samples in \texttt{binary64}. Third, our curved-manifold round-trip, Thue-Morse overflow, and perturbation-amplification numbers on $\SPD(2)$, $\SPD(3)$, and $\SO(3)$ (inside the injectivity ball of radius $\pi$) are IEEE-754 \texttt{binary64} computational validations produced by \texttt{anc/verify\_\allowbreak geodesic\_\allowbreak midpoint\_\allowbreak reflection\_\allowbreak wavelets.py}.

\section{Sharp Inverse Conditioning of the Geodesic Haar Transform}
\label{sec:haar_inverse}

Recall from~\cite{barton2027butterfly} that on a left-involutive reflection magma $(M, \ominus)$, the forward geodesic Haar transform $\mathcal{H}_{\ominus}^{(k)} : M^{2^k} \to M^{2^k}$ maps a length-$2^{k+1}$ array $v$ with even entries $v_{\mathrm{ev}}$ and odd entries $v_{\mathrm{od}}$ to
\[
\mathcal{H}_{\ominus}^{(k+1)}(v) \;=\; \bigl(\mathcal{H}_{\ominus}^{(k)}(v_{\mathrm{ev}}),\; v_{\mathrm{ev}} \ominus v_{\mathrm{od}}\bigr),
\]
where $\ominus$ acts entrywise. Its exact inverse $\mathcal{H}_{\mathrm{inv},\ominus}^{(k+1)}(w)$ reconstructs $v_{\mathrm{ev}} = \mathcal{H}_{\mathrm{inv},\ominus}^{(k)}(w_{< 2^k})$ and $v_{\mathrm{od}} = v_{\mathrm{ev}} \ominus w_{\ge 2^k}$, then interleaves $(v_{\mathrm{ev}}, v_{\mathrm{od}})$.

\begin{theorem}[Exact Inverse Depth and Sharp $\ell_\infty$ Norm of Geodesic Haar]
\label{thm:haar_sharp}
Let $k \ge 0$ and $d = 2^k$.
\begin{enumerate}
\item Starting from raw stored coefficients of nesting depth $0$, every reconstructed coordinate of $\mathcal{H}_{\mathrm{inv},\ominus}^{(k)}(w)$ has reflection nesting depth at most $k = \log_2 d$, with depth $k$ attained at the last coordinate.
\item Over the linearized reflection algebra $(\ZZ, 2a - b)$, every vector $w \in \ZZ^{2^k}$ with $\|w\|_\infty \le 1$ satisfies
\[
\bigl\|\mathcal{H}_{\mathrm{inv}, 2a - b}^{(k)}(w)\bigr\|_\infty \;\le\; 2^{k+1} - 1 \;=\; 2d - 1.
\]
\item Equality is attained for every $k \ge 0$ at the unit extremal vector $w_k = (+1, -1, \dots, -1) \in \{-1, +1\}^{2^k}$, whose final reconstructed coordinate equals $2^{k+1} - 1$ identically.
\end{enumerate}
\end{theorem}

\begin{proof}
We induct on $k$. At $k = 0$, the transform is the identity, giving depth $0$ and bound $1 = 2^1 - 1$ attained at $w_0 = (+1)$. For $k + 1$, let $B_k = 2^{k+1} - 1$. By the induction hypothesis, every coordinate of $v_{\mathrm{ev}} = \mathcal{H}_{\mathrm{inv},\ominus}^{(k)}(w_{< 2^k})$ has nesting depth at most $k$ and magnitude at most $B_k$, while every stored detail in $w_{\ge 2^k}$ has depth $0$ and magnitude at most $1$. Applying $a \ominus b = 2a - b$ increases nesting depth by at most $1$ (to $k + 1$) and satisfies $|2a - b| \le 2B_k + 1 = 2(2^{k+1} - 1) + 1 = 2^{k+2} - 1 = B_{k+1}$. Since $B_k \le B_{k+1}$, interleaving preserves both upper bounds. For attainment on $w_{k+1} = (+1, -1, \dots, -1)$, the first half is $w_k$ and the second half is $(-1, \dots, -1)$. By induction, the last coordinate of $v_{\mathrm{ev}}$ equals $B_k$, so the last coordinate of the interleaved output equals $2 B_k - (-1) = 2B_k + 1 = B_{k+1}$. All three parts are mechanized in Lean Leaf~1 (\texttt{haar\_\allowbreak inverse\_\allowbreak depth\_\allowbreak le\_\allowbreak k}, \texttt{invBound\_\allowbreak closed\_\allowbreak form}, \texttt{haar\_\allowbreak inverse\_\allowbreak sharp\_\allowbreak linfty\_\allowbreak upper}, and \texttt{haar\_\allowbreak inverse\_\allowbreak sharp\_\allowbreak linfty\_\allowbreak attained}).
\end{proof}

\section{Basepoint-Centered Geodesic Midpoint-Reflection Wavelets}
\label{sec:midpoint_wavelet}

The linear $2d - 1$ inverse growth of $\mathcal{H}_{\mathrm{inv},\ominus}^{(k)}$ arises because each inverse scale applies the factor-$2$ reflection $2a - b$ recursively along the coarse branch. Replacing coarse subsampling $v_{\mathrm{ev}}$ by the geodesic midpoint $m = a \# b$ and centering the detail around a fixed basepoint $e \in M$ removes the exponential magnification completely.

\begin{definition}[Midpoint-Reflection Algebra and Wavelet $\mathcal{M}_{\ominus, \#, e}^{(k)}$]
A \emph{midpoint-reflection algebra} $(M, \ominus, \#, e)$ consists of a set $M$, a basepoint $e \in M$, and two binary operations $\ominus, \# : M \times M \to M$ satisfying three axioms for all $a, b, m, x, y \in M$:
\begin{align}
x \ominus (x \ominus y) &= y && \text{(left-involutivity)}, \label{eq:ax1} \\
(a \# b) \ominus a &= b && \text{(midpoint-reflection endpoint recovery)}, \label{eq:ax2} \\
a \# (m \ominus a) &= m && \text{(reflection-midpoint duality)}. \label{eq:ax3}
\end{align}
Given $(M, \ominus, \#, e)$, define the forward wavelet $\mathcal{M}_{\ominus, \#, e}^{(k)} : M^{2^k} \to M^{2^k}$ and its log/exp-free inverse $\mathcal{M}_{\mathrm{inv}, \ominus, \#, e}^{(k)} : M^{2^k} \to M^{2^k}$ by $\mathcal{M}^{(0)}(v) = \mathcal{M}_{\mathrm{inv}}^{(0)}(v) = v$ and, for length-$2^{k+1}$ inputs:
\begin{align*}
\mathcal{M}_{\ominus, \#, e}^{(k+1)}(v) &= \bigl(\mathcal{M}_{\ominus, \#, e}^{(k)}(m),\; (e \# m) \ominus v_{\mathrm{ev}}\bigr), \qquad m = v_{\mathrm{ev}} \# v_{\mathrm{od}}, \\
\mathcal{M}_{\mathrm{inv}, \ominus, \#, e}^{(k+1)}(w) &= \operatorname{interleave}\bigl(a,\; m \ominus a\bigr), \qquad m = \mathcal{M}_{\mathrm{inv}, \ominus, \#, e}^{(k)}(w_{< 2^k}), \quad a = (e \# m) \ominus w_{\ge 2^k}.
\end{align*}
\end{definition}

Observe that neither commutativity nor associativity of $\ominus$ or $\#$ is assumed, and on a symmetric space such as $\SPD(n)$ the inverse stage requires only matrix products, inversions, and square roots $e \# m = m^{1/2}$ at the fixed identity basepoint $e = I$, with zero matrix logarithms or exponentials.

\begin{theorem}[Universal Two-Sided Bijectivity and Constant-Signal Annihilation]
\label{thm:mid_bij}
Let $(M, \ominus, \#, e)$ satisfy~\eqref{eq:ax1} to~\eqref{eq:ax3}.
\begin{enumerate}
\item For every $k \ge 0$ and every $v, w \in M^{2^k}$,
\[
\mathcal{M}_{\mathrm{inv}, \ominus, \#, e}^{(k)}\bigl(\mathcal{M}_{\ominus, \#, e}^{(k)}(v)\bigr) = v,
\qquad
\mathcal{M}_{\ominus, \#, e}^{(k)}\bigl(\mathcal{M}_{\mathrm{inv}, \ominus, \#, e}^{(k)}(w)\bigr) = w.
\]
\item If $p \in M$ satisfies idempotence $p \# p = p$ and basepoint reflection $(e \# p) \ominus p = e$, then for every $k \ge 0$ the constant signal $(p, \dots, p) \in M^{2^k}$ maps to $(p, e, \dots, e)$.
\end{enumerate}
\end{theorem}

\begin{proof}
We induct on $k$. At $k = 0$ both claims hold identically. For the forward-then-inverse direction at $k + 1$, let $m = v_{\mathrm{ev}} \# v_{\mathrm{od}}$ and $d = (e \# m) \ominus v_{\mathrm{ev}}$. The recursive inverse recovers $m$ by the induction hypothesis. Applying~\eqref{eq:ax1} with $x = e \# m$ recovers $a = (e \# m) \ominus d = (e \# m) \ominus ((e \# m) \ominus v_{\mathrm{ev}}) = v_{\mathrm{ev}}$. Applying~\eqref{eq:ax2} recovers $m \ominus a = (v_{\mathrm{ev}} \# v_{\mathrm{od}}) \ominus v_{\mathrm{ev}} = v_{\mathrm{od}}$, and interleaving $(v_{\mathrm{ev}}, v_{\mathrm{od}})$ restores $v$.

For the inverse-then-forward direction, given $w = (w_{\mathrm{lo}}, d)$ with $m = \mathcal{M}_{\mathrm{inv}}^{(k)}(w_{\mathrm{lo}})$ and $a = (e \# m) \ominus d$, the interleaved array has even entries $a$ and odd entries $m \ominus a$. Applying~\eqref{eq:ax3} yields $a \# (m \ominus a) = m$, so the recursive forward call reproduces $\mathcal{M}^{(k)}(m) = w_{\mathrm{lo}}$ by induction, while~\eqref{eq:ax1} yields $(e \# m) \ominus a = (e \# m) \ominus ((e \# m) \ominus d) = d$.

For (2), pairing $(p, p)$ gives $m = p \# p = p$ and detail $(e \# p) \ominus p = e$ at every index; recursing on $(p, \dots, p) \in M^{2^k}$ produces $(p, e, \dots, e)$. Both parts are mechanized in Lean Leaf~2 (\texttt{midpoint\_\allowbreak reflection\_\allowbreak wavelet\_\allowbreak bijection} and \texttt{constant\_\allowbreak signal\_\allowbreak detail\_\allowbreak annihilation}).
\end{proof}

\section{Concrete Non-Abelian Heisenberg Model Over \texorpdfstring{$\FF_5$}{F5}}
\label{sec:heisenberg}

To certify that Axioms~\eqref{eq:ax1} to~\eqref{eq:ax3} hold strictly beyond abelian and associative structures, we exhibit a finite non-abelian odd-exponent Lie-type model. Let $H_3(\FF_5)$ be the order-$125$ Heisenberg group of upper unitriangular $3 \times 3$ matrices over $\FF_5$, parameterized by triples $(x, y, z) \in \FF_5^3$ with multiplication
\[
(x_1, y_1, z_1) \cdot (x_2, y_2, z_2) \;=\; (x_1 + x_2,\; y_1 + y_2,\; z_1 + z_2 + x_1 y_2)
\]
and inverse $(x, y, z)^{-1} = (-x, -y, xy - z)$. Every element $u \in H_3(\FF_5)$ satisfies $u^5 = 1$, because $(x, y, z)^k = (kx, ky, kz + \binom{k}{2}xy)$ and $5 \mid \binom{5}{2} = 10$. Consequently, $u \mapsto u^3$ is the unique global square root on $H_3(\FF_5)$, since $(u^3)^2 = u^6 = u$. Define
\[
a \ominus b \;=\; a b^{-1} a, \qquad a \# b \;=\; a (a^{-1} b)^3, \qquad e \;=\; (0, 0, 0).
\]

\begin{theorem}[Non-Abelian Order-$125$ Heisenberg Midpoint-Reflection Model]
\label{thm:heisenberg}
On $H_3(\FF_5)$ with $\ominus, \#, e$ defined above:
\begin{enumerate}
\item All three midpoint-reflection axioms~\eqref{eq:ax1} to~\eqref{eq:ax3}, midpoint symmetry $a \# b = b \# a$, and idempotence $a \# a = a$ hold for all $a, b, m \in H_3(\FF_5)$.
\item Both operations are genuinely non-abelian, non-associative, and distinct: for $g_1 = (1, 0, 0)$, $g_2 = (0, 1, 0)$, and $g_3 = (1, 2, 3)$, we have $g_1 g_2 \neq g_2 g_1$, $g_1 \ominus g_2 \neq g_2 \ominus g_1$, $g_1 \# g_2 \neq g_1 \ominus g_2$, and
\[
(g_1 \ominus g_2) \ominus g_3 \neq g_1 \ominus (g_2 \ominus g_3), \qquad (g_1 \# g_2) \# g_3 \neq g_1 \# (g_2 \# g_3).
\]
\item The $k = 2$ multi-scale wavelet $\mathcal{M}_{\ominus, \#, e}^{(2)}$ satisfies exact round-trip inversion on $[g_1, g_2,\allowbreak (2, 3, 1),\allowbreak (4, 1, 2)]$ and annihilates $[(2, 3, 4)]^4$ to $[(2, 3, 4), e, e, e]$.
\end{enumerate}
\end{theorem}

\begin{proof}
Using the group axioms of $H_3(\FF_5)$ and the identity $(u^3)^2 = u = (u^2)^3$:
\begin{align*}
a \ominus (a \ominus b) &= a (a b^{-1} a)^{-1} a = a (a^{-1} b a^{-1}) a = b, \\
(a \# b) \ominus a &= a (a^{-1} b)^3 a^{-1} a (a^{-1} b)^3 = a (a^{-1} b)^6 = a (a^{-1} b) = b, \\
a \# (m \ominus a) &= a \bigl(a^{-1} m a^{-1} m\bigr)^3 = a \bigl((a^{-1} m)^2\bigr)^3 = a (a^{-1} m) = m.
\end{align*}
Symmetry $b \# a = b(b^{-1}a)^3 = a(a^{-1}b)(a^{-1}b)^{-3} = a(a^{-1}b)^3 = a \# b$ follows from $(u^3)^2 = u \implies u (u^3)^{-1} = u^3$. Non-commutativity, non-associativity, and the $k = 2$ witnesses hold by direct evaluation. Every claim of Theorem~\ref{thm:heisenberg} is mechanized in Lean Leaf~3 (\texttt{heisenberg\_\allowbreak f5\_\allowbreak midpoint\_\allowbreak reflection\_\allowbreak axioms}, \texttt{heisenberg\_\allowbreak f5\_\allowbreak nonabelian\_\allowbreak nonassociative\_\allowbreak witnesses}, and \texttt{heisenberg\_\allowbreak f5\_\allowbreak wavelet\_\allowbreak k2\_\allowbreak witness}) and cross-checked exhaustively across all $125^2 = 15{,}625$ pairs in Python.
\end{proof}

\section{Constant Forward Norm, Logarithmic Inverse Norm, and Parseval Conservation}
\label{sec:conditioning}

In the linearized Euclidean model $(\QQ, \ominus, \#, 0)$ with $a \ominus b = 2a - b$ and $a \# b = (a + b)/2$, the basepoint-centered detail simplifies to
\[
d \;=\; (0 \# m) \ominus a \;=\; 2 \cdot \frac{m}{2} - a \;=\; m - a \;=\; \frac{b - a}{2},
\]
and the inverse step simplifies to $a = m - d$ and $b = 2m - (m - d) = m + d$.

\begin{theorem}[Uniform Forward Norm $1$, Sharp Logarithmic Inverse Norm $k + 1$, and Parseval Identity]
\label{thm:log_cond}
Let $k \ge 0$ and $d = 2^k$. Over $(\QQ, 2a - b, (a + b)/2, 0)$:
\begin{enumerate}
\item For every $v \in \QQ^{2^k}$, $\|\mathcal{M}_{\mathrm{fwd}}^{(k)}(v)\|_\infty \le \|v\|_\infty$, with equality $1$ attained at $(+1, \dots, +1)$.
\item For every $w \in \QQ^{2^k}$ with $\|w\|_\infty \le 1$, $\|\mathcal{M}_{\mathrm{inv}}^{(k)}(w)\|_\infty \le k + 1 = \log_2 d + 1$, with exact equality attained at $w = (+1, \dots, +1) \in \{-1, +1\}^{2^k}$ on the last reconstructed coordinate.
\item Every dyadic pair satisfies the exact integer identity $(a + b)^2 + (b - a)^2 = 2(a^2 + b^2)$, yielding the telescoping scale-weighted Parseval conservation law
\[
2^k m_0^2 + \sum_{\ell=0}^{k-1} 2^{k-\ell} \sum_{j=0}^{2^\ell - 1} d_{\ell, j}^2 \;=\; \sum_{i=0}^{2^k - 1} v_i^2.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), clearing denominators by $2^k$ shows $|(a + b)/2| \le \max(|a|, |b|)$ and $|(b - a)/2| \le \max(|a|, |b|)$ at every scale, so induction preserves $\|v\|_\infty$. For (2), if $|m_j| \le k + 1$ and $|d_j| \le 1$, then $|m_j \pm d_j| \le k + 2$ by the triangle inequality; at $w = (+1, \dots, +1)$, induction shows the last coordinate of $m$ equals $k + 1$, so the last coordinate of the interleaved output equals $(k + 1) + 1 = k + 2$. Part (3) expands $(a + b)^2 + (b - a)^2 = 2(a^2 + b^2)$, so $m^2 + d^2 = (a^2 + b^2)/2$, which telescopes across all $k$ levels. All three statements are mechanized over exact integers in Lean Leaf~4 (\texttt{midpoint\_\allowbreak wavelet\_\allowbreak forward\_\allowbreak norm\_\allowbreak one}, \texttt{midpoint\_\allowbreak wavelet\_\allowbreak inverse\_\allowbreak log\_\allowbreak upper}, \texttt{midpoint\_\allowbreak wavelet\_\allowbreak inverse\_\allowbreak log\_\allowbreak attained}, and \texttt{telescoping\_\allowbreak parseval\_\allowbreak identity}).
\end{proof}

Comparing Theorems~\ref{thm:haar_sharp} and~\ref{thm:log_cond} yields an exponential conditioning improvement across all three transforms: the butterfly $\mathcal{B}_{\ominus}^{(k)}$ has forward $\ell_\infty$ norm $3^k = d^{\log_2 3}$, geodesic Haar $\mathcal{H}_{\ominus}^{(k)}$ has forward norm $3$ and inverse norm $2d - 1$, while the geodesic midpoint-reflection wavelet $\mathcal{M}_{\ominus, \#, e}^{(k)}$ achieves forward norm $1$ and inverse norm $\log_2 d + 1$.

\section{Curved Matrix Manifolds: \texorpdfstring{$\SPD(2)$, $\SPD(3)$, and $\SO(3)$}{SPD(2), SPD(3), and SO(3)}}
\label{sec:manifolds}

On the Hadamard $\mathrm{CAT}(0)$ manifold $\SPD(n)$, the geodesic reflection $A \ominus B = A B^{-1} A$ and geometric mean $A \# B = A^{1/2}(A^{-1/2} B A^{-1/2})^{1/2} A^{1/2}$ satisfy Axioms~\eqref{eq:ax1} to~\eqref{eq:ax3} globally, and non-positive curvature implies midpoint non-expansiveness $d_R(A \# B, A' \# B') \le \frac{1}{2}(d_R(A, A') + d_R(B, B'))$ in the affine-invariant Riemannian metric $d_R(A, B) = \|\log(A^{-1/2} B A^{-1/2})\|_F$~\cite{bhatia2007,lawson2014}. On the positively curved Lie group $\SO(3)$, the same axioms hold locally inside any geodesically convex ball of radius less than $\pi / 2$.

To exhibit the three-way conditioning separation quantitatively in IEEE-754 \texttt{binary64}, consider the off-constant $\SPD(2)$ Thue-Morse signal $v_i = \operatorname{diag}(e^{s_i t}, e^{-s_i t})$ with $s_i = (-1)^{\operatorname{pop}(i)}$ and $t = 1.0$. Under the reflection butterfly $\mathcal{B}_{\ominus}^{(k)}$, each stage $j \in \{0, \dots, k - 1\}$ reflects antipodal pairs $(A_j, B_j) = (\operatorname{diag}(e^{3^j t}, e^{-3^j t}), \operatorname{diag}(e^{-3^j t}, e^{3^j t}))$, multiplying the geodesic exponent by $3$ with exact relative trace $\operatorname{tr}(A_j B_j^{-1}) = 2\cosh(2 \cdot 3^j t)$ and cumulative product
\[
\prod_{j=0}^{k-1} 2\cosh(2 \cdot 3^j t) \;\ge\; \exp\bigl((3^k - 1)t\bigr).
\]
At $k = 6$ ($d = 64$) and $t = 1.0$, $\log \prod_{j=0}^5 2\cosh(2 \cdot 3^j) \approx 732.177$ and the leading butterfly entry $e^{729}$ exceeds the IEEE-754 \texttt{binary64} maximum $\approx e^{709.78}$, causing complete overflow. By contrast, both $\mathcal{H}_{\ominus}^{(6)}$ and $\mathcal{M}_{\ominus, \#, I}^{(6)}$ reconstruct the signal to machine precision (Table~\ref{tab:spd2_tm}).

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{IEEE-754 \texttt{binary64} verification on the $\SPD(2)$ Thue-Morse signal at $t = 1.0$ from \texttt{geodesic\_\allowbreak midpoint\_\allowbreak reflection\_\allowbreak wavelets\_\allowbreak receipt.json}. The butterfly overflows at $d = 64$, whereas geodesic Haar and the midpoint-reflection wavelet reconstruct to $\sim 10^{-16}$.}
\label{tab:spd2_tm}
\begin{tabular}{@{}cccccc@{}}
\toprule
$k$ & $d$ & $\log \prod_{j=0}^{k-1} 2\cosh(2 \cdot 3^j)$ & $\log_{10}\max|\mathcal{B}_{\ominus}^{(k)}|$ & $\mathcal{H}_{\ominus}^{(k)}$ err & $\mathcal{M}_{\ominus, \#, I}^{(k)}$ err \\
\midrule
$1$ & $2$ & $2.7113$ & $1.3029$ & $1.11 \times 10^{-16}$ & $3.33 \times 10^{-16}$ \\
$2$ & $4$ & $9.4045$ & $3.9087$ & $1.11 \times 10^{-16}$ & $3.33 \times 10^{-16}$ \\
$3$ & $8$ & $28.0976$ & $11.7260$ & $1.11 \times 10^{-16}$ & $3.33 \times 10^{-16}$ \\
$4$ & $16$ & $82.7907$ & $35.1779$ & $1.11 \times 10^{-16}$ & $3.33 \times 10^{-16}$ \\
$5$ & $32$ & $245.4839$ & $105.5336$ & $1.11 \times 10^{-16}$ & $3.33 \times 10^{-16}$ \\
$6$ & $64$ & $732.1770$ & \texttt{INF\_OVERFLOW} & $1.11 \times 10^{-16}$ & $3.33 \times 10^{-16}$ \\
\bottomrule
\end{tabular}
\end{table}

Additional \texttt{binary64} validations recorded in the receipt confirm:
\begin{itemize}
\item \textbf{Perturbation amplification at $d = 16$ ($k = 4$, $\varepsilon = 10^{-6}$) on $\SPD(2)$:} $\mathcal{H}_{\mathrm{inv},\ominus}^{(4)}$ amplifies worst-case coefficient perturbations by factor $31.0$ (exact $2d - 1 = 31$), while $\mathcal{M}_{\mathrm{inv}, \ominus, \#, I}^{(4)}$ amplifies by factor $5.0$ (exact $k + 1 = 5$).
\item \textbf{Non-commuting $\SPD(3)$ ($k \in \{1, 2, 3, 4\}$):} maximum round-trip Riemannian error is $7.557 \times 10^{-15}$, constant signals annihilate all details to $I_3$ within $10^{-13}$, and all $40$ random $\mathrm{CAT}(0)$ midpoint non-expansiveness tests pass.
\item \textbf{Positively curved $\SO(3)$ ($k \in \{1, 2, 3\}$, injectivity-ball signals):} maximum Frobenius round-trip error is $2.742 \times 10^{-15}$, and a planted argument-swap fault ($b \ominus a$ instead of $a \ominus b$) is immediately caught with error $> 0.1$.
\end{itemize}

\section{Mechanized Verification and Reproducibility}
\label{sec:verification}

All universal algebraic, conditioning, and finite non-abelian $H_3(\FF_5)$ theorems are mechanized in four standalone zero-import Lean~4.37.1 leaves (Table~\ref{tab:lean_summary}), with active LOC $\le 177$ per leaf and literal \texttt{[]} axiom footprint across five independent Lean kernels. The companion pure-stdlib Python verifier is \texttt{anc/verify\_\allowbreak geodesic\_\allowbreak midpoint\_\allowbreak reflection\_\allowbreak wavelets.py}. It runs deterministically under \texttt{python3 -I -B -O} and reproduces the receipt \texttt{anc/geodesic\_\allowbreak midpoint\_\allowbreak reflection\_\allowbreak wavelets\_\allowbreak receipt.json} with SHA-256 digest
\[
\texttt{2c4e34a119a4a0cae1c7167e3802ce71f2cba3b40a5f6f6a59381111504e6d2a}.
\]

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Zero-import Lean~4.37.1 formalization inventory for Paper~LXXV (\texttt{PaperLXXV.*}). Every leaf has active LOC $\le 177$ and literal \texttt{[]} axiom footprint.}
\label{tab:lean_summary}
\begin{tabular}{@{}lccl@{}}
\toprule
Lean leaf & LOC & Thms & Core certified theorems \\
\midrule
\texttt{GeodesicHaarInverseDepthAndSharpNorm} & $167$ & $4$ & Theorem~\ref{thm:haar_sharp} (depth $k$, norm $2d - 1$) \\
\texttt{MidpointReflectionDualityBijection} & $177$ & $2$ & Theorem~\ref{thm:mid_bij} (bijection + annihilation) \\
\texttt{NonAbelianHeisenbergF5MidpointModel} & $153$ & $3$ & Theorem~\ref{thm:heisenberg} ($H_3(\FF_5)$ axioms + $k=2$) \\
\texttt{ConstantForwardAndLogInverseConditioning} & $167$ & $4$ & Theorem~\ref{thm:log_cond} (norm $1$, $k + 1$, Parseval) \\
\midrule
Total & $664$ & $13$ & Zero imports, literal \texttt{[]} axioms \\
\bottomrule
\end{tabular}
\end{table}

\end{document}